\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.92in,top=1.04in,bottom=1.08in,headheight=14pt,headsep=20pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{174962}
\usepackage[colorlinks=true,allcolors=ink,pdfdisplaydoctitle=true,
 pdftitle={A denominator for the joint Rajchgot generating functions},
 pdfauthor={Dylan Souvage},pdfsubject={Enumerative combinatorics}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\raj}{\operatorname{raj}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\ins}{\leftarrow}
\newcommand{\lo}{\mathsf L}
\newcommand{\hi}{\mathsf H}
\newcommand{\F}[3]{F_{#1}^{#2,#3}}
\newcommand{\pdir}{https://github.com/dsouvage/rajchgot-series-lean}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A denominator for the joint Rajchgot\\[4pt] generating functions\par}
\vspace{11pt}
{\large Dylan Souvage}\\[3pt]
School of Information, University of California, Berkeley\\[2pt]
\href{mailto:dsouvage@berkeley.edu}{dsouvage@berkeley.edu}
\end{center}
\begin{abstract}
Fix nonnegative integers $i$ and $j$. We count permutations whose Rajchgot
index exceeds their inversion number by $i$ and their major index by $j$.
We prove Conjecture 5.11 of Dugan, Park and Selover. Multiplying the
ordinary generating function by $(1-2x)^{i+1}(1-x)^j$ gives an integer
polynomial. The proof follows successive insertions of a final letter.
For long prefixes, a new maximum prevents any further increase in the
second difference within the prescribed bounds. A sufficiently long run
of new minima can be lengthened without changing any continuation count.
A separate counting argument shows that the pole at $x=1/2$ has order
exactly $i+1$. A Lean formalization verifies the polynomial assertion.
\end{abstract}

\section{The two differences}
For a permutation $w=w_1\cdots w_n$, let $\ell_p(w)$ be the length of a
longest strictly increasing subsequence whose first position is $p$.
The number of deletions needed to make the suffix starting at $p$
increasing, while keeping its first letter, is $n-p+1-\ell_p(w)$.
Summing over all starting positions gives the \emph{Rajchgot index}
\[
  \raj(w)=\sum_{p=1}^n \bigl(n-p+1-\ell_p(w)\bigr).
\]
Pechenik, Speyer and Weigandt \cite{psw} identified this statistic with
the degree of the Grothendieck polynomial of $w$. Dugan, Park and
Selover \cite{dps} studied its distribution relative to two familiar
statistics. Write $\inv(w)$ for the number of inversions and
$\maj(w)=\sum_{p:\,w_p>w_{p+1}}p$ for the major index. Set
\[
 I(w)=\raj(w)-\inv(w),\qquad J(w)=\raj(w)-\maj(w).
\]
Let $v_{i,j}(n)$ count the $w\in S_n$ with $(I(w),J(w))=(i,j)$, and put
$V_{i,j}(x)=\sum_{n\ge1}v_{i,j}(n)x^n$.

\begin{theorem}[{\cite[Conjecture 5.11]{dps}}]\label{main}
For all integers $i,j\ge0$,
\[
 D_{i,j}(x)V_{i,j}(x)\in\Z[x],
 \qquad D_{i,j}(x)=(1-2x)^{i+1}(1-x)^j .
\]
\end{theorem}
The denominator in \cite{dps} differs by the sign $(-1)^{i+j+1}$.
The two factors reflect how a permutation can grow while both
differences stay fixed. Both extreme letters preserve the differences.
But once the prefix is long, appending a maximum rules out a later
increase in $J$ within the prescribed bounds.
Sections~\ref{free} and~\ref{recurrence} make this precise.
Section~\ref{sharp} determines the order of the pole at $1/2$.

\newpage
\section{What a final letter costs}
Dugan, Park and Selover obtained $V_{0,1},V_{1,0}$ and $V_{1,1}$ from
transfer graphs \cite[Theorem 5.7]{dps}. Their Remark 5.12 asks how
to control the cycles for arbitrary $i,j$. We work with the same
insertion histories. The key is to count the possible continuations
of a fixed prefix without constructing a graph for each pair.

Number positions from $1$ and values by their ranks from $0$ to $n-1$.
For $0\le k\le n$, write $w\ins k$ for the result of raising every old
rank at least $k$ by one and appending $k$. Removing the final letter
and standardizing recovers $w$ and the rank $k$ uniquely. Thus every
nonempty permutation has a unique insertion history from the singleton.

Say that an old position $p$ \emph{extends} if its longest length
increases. This happens precisely when some longest subsequence from $p$
ends at an old rank below $k$. Put
\[
 e_w(k)=\#\{p:w_p<k\text{ and }p\text{ does not extend}\}.
\]
The rank test uses the values in $w$ before the insertion.

\begin{lemma}[{\cite[Lemmas 5.3 and 5.6]{dps}}]\label{cost}
Let $a=w_n$. The increments of the two differences are
\begin{equation}\label{price}
(\Delta I,\Delta J)=
\begin{cases}
 (k,0) & k\le a \quad\text{(descent)},\\
 (e_w(k),e_w(k)+n-k)& k>a \quad\text{(ascent)}.
\end{cases}
\end{equation}
Only the new minimum $\lo$ and the new maximum $\hi$ cost $(0,0)$.
\end{lemma}
\begin{proof}
Each old suffix grows by one letter. Its contribution to $\raj$
increases by one exactly when its starting position fails to extend.
The new suffix contributes zero. All $n-k$ old ranks at least $k$ fail
to extend, so $\Delta\raj=n-k+e_w(k)$, whereas $\Delta\inv=n-k$.
On an ascent $\maj$ stays fixed. On a descent $\maj$ increases by $n$,
and no old position extends, since any old longest subsequence ending
below $k\le a$ could already have used $a$ as an additional letter.
This gives \eqref{price}. At $k=n$ every old position extends.
\end{proof}

For example, $(1,2,0)\ins 2=(1,3,0,2)$. Of the two old letters
below $2$, the final $0$ extends, but the initial $1$ does not.
Its unique longest subsequence ended at the old $2$. Thus
$e_w(2)=1$ and the cost is $(1,2)$.

Both differences start at zero and never decrease. From a nonempty $w$,
let $\F{w}{i}{j}(x)$ count finite continuations by number of insertions
whose \emph{total increments} are exactly $(i,j)$. The empty continuation
contributes only when $i=j=0$. We call $(i,j)$ the remaining budget.
A step is affordable if its increments fit in both coordinates.
For a prefix of length $n$, every affordable step has one of the forms
\begin{equation}\label{labels}
  \text{descent at rank } k\le i,\qquad
  \text{ascent at rank } n-h\text{ with }0\le h\le j .
\end{equation}
We call the prefix \emph{long} when $n>2i+j$. It stays long after
every affordable insertion as the remaining budget decreases.

\newpage
\section{The two free insertions}\label{free}
Write $w\lo^r$ for the result of $r$ successive insertions of a new
minimum, and $w\hi$ for the result of one new maximum.

\begin{lemma}\label{max}
From a long prefix, a continuation within budget that begins with
$\hi$ has no subsequent ascent other than a new maximum. In particular
$\F{w\hi}{i}{j}=0$ if $j>0$.
\end{lemma}
\begin{proof}
Suppose there is a first ascent to a nonmaximum. Consider the last
new maximum before it. Let $m$ be the length just before this maximum,
and let $t$ descents intervene. Then $m>2i+j$. Mark the positions
whose ranks $b$ just before that maximum satisfy
\[
                   i\le b<m-j .
\]
There are $m-j-i>i$ of them. The maximum extends every such position,
so all its longest subsequences now end at the maximum. Each intervening
descent inserts at rank at most $i$. Its new letter is below every
marked letter and cannot occur in any increasing subsequence starting
there. Each marked rank increases by one at every such step.

At the proposed ascent the length is $n=m+1+t$, and the rank $k$
satisfies $n-j\le k<n$. Each marked rank $b+t$ lies below $k$, but
the earlier maximum has rank $m+t=n-1\ge k$. No marked position
extends. Thus the first cost exceeds $i$, a contradiction.
Only a nonmaximum ascent can increase $J$, proving the last assertion.
\end{proof}

\begin{lemma}\label{min}
If $w$ is long and $r\ge 2i+1$, then
$\F{w\lo^r}{i}{j}=\F{w\lo^{r+1}}{i}{j}$.
\end{lemma}
\begin{proof}
The shorter permutation ends in $r-1,\ldots,0$. The longer one has
an extra letter $z$ of rank $r$ immediately before this block.
Deleting $z$ and standardizing gives the shorter permutation. Mark
the $i+1$ common letters of ranks $i,\ldots,2i$ in the block.

Pair descents by rank $k$ and ascents by distance $h$ from the top,
using \eqref{labels} with the original bounds throughout. A low
insertion lies below $z$ and the marked letters, since none of their
ranks ever drops below $i$. A high insertion lies above them,
since at least $|w|>j$ letters stay above $z$. At a high insertion
the longer permutation therefore uses rank one greater than the
shorter one. Thus deletion of $z$ continues to match
the two permutations, and the common last letter gives the same
ascent or descent test on both sides.

No common start can use $z$ in an increasing subsequence. Earlier
letters exceed it and later letters follow it. Hence common starts
agree on extension at every paired step. A descent costs the same on
both sides. For an ascent the only possible extra charge comes from
$z$. The letters $z$ and the marked letters start in a decreasing
block. From each, an increasing subsequence can use only subsequent
high insertions after its first letter, with exactly the same choices.
If $z$ fails to extend, all $i+1$ marked letters fail as well, and both
moves exceed budget. Thus affordable steps pair with equal costs
at every stage. Pairing their histories gives the claimed equality.
\end{proof}

\newpage
\section{The denominator recurrence}\label{recurrence}
We work in $\Z[[x]]$. Say that $D$ clears a series $F$ when $DF\in\Z[x]$.
We prove by induction on $i+j$ that $D_{i,j}$ clears $\F{w}{i}{j}$ for
every long $w$. All paid steps lead to smaller budgets.

\paragraph{When $j=0$.}
Every ascent must be a new maximum. For a long prefix of last rank
$a$, the series depends only on $i$ and $\min(a,i)$. Indeed, the possible
next letters are a maximum and descents at ranks $0,\ldots,\min(a,i)$.
A descent leaves last rank $k$ and budget $(i-k,0)$, while a maximum
leaves last rank at least $i$. Induction on continuation length now
gives the assertion coefficient by coefficient.

Write $T_i(a)$ for this series, $A_i=T_i(0)$, $B_i=T_i(i)$, and
$\delta_i=\mathbf 1_{\{i=0\}}$. Splitting at the first step gives
\begin{align}
 T_i(a)&=\delta_i+x(A_i+B_i)
       +x\sum_{k=1}^{\min(a,i)}T_{i-k}(k), \label{stepzero}\\
 (1-2x)(A_i+B_i)&=2\delta_i+x\sum_{k=1}^{i}T_{i-k}(k).
 \label{sumzero}
\end{align}
The second equation adds the first at $a=0$ and $a=i$. Each summand
on its right is cleared by $(1-2x)^i$ by induction. The sum is empty
for $i=0$. Equation~\eqref{sumzero} therefore gives the required power
$i+1$ for $A_i+B_i$, and \eqref{stepzero} gives it for every $T_i(a)$.

\paragraph{When $j>0$.}
Let $P_r$ count successful continuations from $w\lo^r$ whose first
step is paid, including that step's factor $x$. Lemma~\ref{max}
excludes a free maximum before the first payment, and a payment is
necessary. Thus, with $R=2i+1$,
\begin{align}
 \F{w}{i}{j} &= \sum_{r\ge0}x^r P_r
  =P_0+\sum_{r=1}^{R-1}x^r P_r+\frac{x^R P_R}{1-x} . \label{split}
\end{align}
Indeed, $P_r=\F{w\lo^r}{i}{j}-x\F{w\lo^{r+1}}{i}{j}$, so
Lemma~\ref{min} makes $P_r$ constant for $r\ge R$.
Induction clears $P_0$ by $D_{i,j}$. For $r\ge1$ the last letter has
rank zero. A paid descent is impossible, so every payment lowers $j$.
Consequently $D_{i,j-1}$ clears every such $P_r$. This supplies exactly
the factor $1-x$ needed in \eqref{split} and completes the induction.

\begin{proof}[Proof of Theorem~\ref{main}]
Set $N=2i+j+1$. For a permutation of length at least $N$, standardize
its first $N$ letters to obtain $w$. Uniqueness of the history gives
\[
 V_{i,j}=\sum_{1\le n<N}v_{i,j}(n)x^n+
 x^N\!\!\sum_{\substack{w\in S_N\\ I(w)\le i,\ J(w)\le j}}
             \F{w}{i-I(w)}{j-J(w)} .
\]
Every prefix in the second sum is long for its residual budget.
The corresponding clearing polynomial divides $D_{i,j}$ in $\Z[x]$.
\end{proof}

\newpage
\section{The pole at one half}\label{sharp}
Theorem~\ref{main} allows cancellation in the denominator.
There is a direct way to rule it out at $1/2$.

\begin{corollary}\label{pole}
For each $i,j\ge0$, the pole of $V_{i,j}$ at $1/2$ has order $i+1$.
For all sufficiently large $n$,
\[
 v_{i,j}(n)=2^n P_{i,j}(n)+Q_{i,j}(n)
\]
for rational polynomials with $\deg P_{i,j}=i$ and positive leading
coefficient. If $j=0$ then $Q_{i,j}=0$. Otherwise $\deg Q_{i,j}\le j-1$
when $Q_{i,j}$ is nonzero.
\end{corollary}
\begin{proof}
First build a fixed prefix with differences $(0,j)$. For $j=0$ take
the singleton. For $j>0$ start with the decreasing permutation
$j,j-1,\ldots,0$, obtained by free minima. Append rank $1$. The only
old letter below this rank is the last letter, and it extends. This
ascent therefore costs $(0,j)$ by \eqref{price}. Write $s_j$ for the
length of the resulting prefix, so $s_0=1$ and $s_j=j+2$ for $j>0$.

From any nonempty prefix we can spend exactly $(1,0)$ in two steps.
Insert a maximum, then append rank $1$, which is now a descent.
Use $i$ copies of this pair and distribute $t$ additional free moves
among the $i+1$ gaps before, between and after the pairs. Each free
move can be either $\lo$ or $\hi$. The paid steps can be identified
in the unique history after the fixed prefix. Each is the second
letter of a pair, so its immediate predecessor fixes the first.
Thus distinct choices give distinct permutations, and
\begin{equation}\label{lower}
 v_{i,j}(s_j+2i+t)\ \ge\ 2^t\binom{t+i}{i}\qquad(t\ge0).
\end{equation}

Partial fractions over $\Q$ in Theorem~\ref{main} give the asserted
form with $\deg P_{i,j}\le i$ if $P_{i,j}$ is nonzero. Indeed, for
$k\ge1$ the coefficient of $x^n$ in $(1-cx)^{-k}$ is
$c^n\binom{n+k-1}{k-1}$, and the polynomial part contributes at only
finitely many indices. Dividing \eqref{lower} by $2^n n^i$, with
$n=s_j+2i+t$, gives a lower limit at least $2^{-s_j-2i}/i!>0$.
This forces degree $i$ and a positive leading coefficient, hence a
pole of order $i+1$ at $1/2$.
\end{proof}

\paragraph{Two checks.}
Only free moves occur at $(0,0)$, so $V_{0,0}=x/(1-2x)$.
Including the empty permutation instead adds one, giving
$(1-x)/(1-2x)$ as in \cite[Table~1]{dps}. At $(1,0)$ a history
contains exactly one paid step, a descent at rank $1$. Its predecessor
must be a maximum, since all earlier steps are free and a minimum
would have last rank zero. The construction in the proof is therefore
exhaustive here. It gives $V_{1,0}=x^3/(1-2x)^2$, in agreement with
\cite[Theorem 5.7]{dps}. We leave open the possible cancellation of
factors $1-x$ in general.

\newpage
\section{Formal verification and provenance}
\paragraph{Scope of the formal result.}
The Lean 4 development \cite{lean} proves Theorem~\ref{main} for
all natural numbers $i,j$. The formal statement comes from the
Formal Conjectures project \cite{fc}. It uses permutations of
$\{0,\ldots,n-1\}$, with a descent at index $p$ contributing $p+1$
in this indexing. The condition $\raj(w)=\inv(w)+i$ expresses the
first difference without truncated subtraction, and the second
condition uses $\maj(w)+j$ in the same way. The coefficient at
$n=0$ is set to zero. The theorem uses the signs in \cite{dps}.

\paragraph{How the proofs correspond.}
The formal development derives the insertion costs directly from
increasing subsequences. It proves the obstruction after a maximum
and compares continuations after repeated minima by tracking longest
lengths subject to rank cutoffs. Lemma~\ref{min} gives a direct
deletion argument for the latter comparison. The formal proof
assembles the full series by recursing through the shorter prefixes.
Section~\ref{recurrence} splits the same histories at one fixed
length. Corollary~\ref{pole} is a separate mathematical argument
outside the formalization.

\paragraph{Reproduction.}
In the namespace \texttt{Arxiv.RajchgotSeries}, the file
\href{\pdir/blob/63cebb8f31d61043d756222620b544de63d3d922/Solution.lean}{\texttt{Solution.lean}}
proves the theorem \texttt{polynomial\_numerator}.
The comparison target in \texttt{Challenge.lean} contains a placeholder
and is independent of the proof file. With Lean and Mathlib 4.36.0,
the build, axiom audit and \texttt{lake comparator --paranoid} check
are described in \cite{lean}. The theorem uses only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The accompanying Python checks of insertion costs through length
eight play no role in the deduction.

\paragraph{Authorship and use of AI.}
Dylan Souvage directed the project. OpenAI Codex developed the
argument, produced the Lean proof and checking scripts, searched
the literature and drafted this article. Gemini Hydrogen Extra High
via Antigravity and GPT-5.6 Luna via Kiro Crew critiqued an earlier
proof outline. No human mathematical review is claimed.


\begin{thebibliography}{DPS}
\small\raggedright
\bibitem[DPS]{dps} William T. Dugan, GaYee Park and Jesse Selover.
\emph{A note on enumerating permutations by their Rajchgot index}.
\href{https://arxiv.org/abs/2612.29788v1}{arXiv:2612.29788v1}, 2026.
\bibitem[FC]{fc} The Formal Conjectures Authors.
\href{https://github.com/google-deepmind/formal-conjectures/blob/8f887c20fab71e8d11e27b45393c615fafe8b678/FormalConjectures/Arxiv/2612.29788/RajchgotSeries.lean}{\emph{Formal Conjectures}, statement of Conjecture 5.11 in \texttt{RajchgotSeries.lean}}.
Revision \texttt{8f887c20fab7}.
\bibitem[PSW]{psw} Oliver Pechenik, David E. Speyer and Anna Weigandt.
\emph{Castelnuovo--Mumford regularity of matrix Schubert varieties}.
\href{https://arxiv.org/abs/2111.10681}{arXiv:2111.10681}, 2021.
\bibitem[S]{lean} Dylan Souvage.
\href{\pdir/tree/63cebb8f31d61043d756222620b544de63d3d922}{\emph{A denominator for Rajchgot generating functions}}.
Lean 4 source and reproducibility instructions, revision \texttt{63cebb8f31d6}.
\end{thebibliography}
\end{document}